\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The logarithmic stress partner of critical square-bond percolation},pdfauthor={Yan Ru Pei},pdfkeywords={conformal field theory, critical phenomena, random-cluster model}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}

\newcommand{\bL}{\overline L}

\newcommand{\ii}{\mathrm i}

\title{\bfseries The logarithmic stress partner\\of critical square-bond percolation}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{Version 4, December 24, 2026\\[2pt]\small\DOI{10.5281/zenodo.25603597}}
\begin{document}
\maketitle
\begin{abstract}
We construct a logarithmic partner of the vacuum stress in the
paired space of critical square-bond connectivity coefficients.
The argument given here is conditional. We assume transfer and Ward properties of this
space, comparison estimates and interchanges of limits for bounded loop
observables near the marks, and continuity in the cluster weight with
uniform bounds on the generating functions. We list these assumptions
explicitly and do not prove them here. A later preprint of the author proves
the same coefficient and the same coupling without them.
The construction identifies the bulk coupling \(b=-5\) through a
linear logarithm in the probability that two specified pairs form
distinct clusters. The key step is to exclude a second coefficient
at the vacuum level by testing a Möbius flow on a bounded loop
observable. The continuity is needed only for ordinary connectivity
samples. The construction takes place in the plane
after the mesh limit. The plane densities are taken from an earlier
preprint of the author. They rest on a theorem on the loops in the whole
plane from a recent preprint of OpenAI, which we take as given. It is not
yet refereed. Its proof shares a step with an earlier preprint of OpenAI,
and a public audit disputes this step there.
\end{abstract}

\section{A four-site test for a zero-norm stress}

At central charge zero a nonzero stress tensor can have zero
self-pairing. A second vector can then pair with it and make
dilations nondiagonal. Vasseur, Gainutdinov, Jacobsen and Saleur
\cite{V} predicted the bulk number \(-5\) from the collision
with a spin-two four-leg field. Logarithms in scalar percolation
events were studied in \cite{VJ}. We address the spin-two
collision on exact square-bond events. The issue is to exhibit
the vector in a space tested by ordinary clusters and to fix the
coefficient in that normalization.

Let \(P_{12|34}\) be the scaling density that sites \(1,2\)
belong to one cluster and \(3,4\) to a distinct one.
We use full-plane square-lattice FK densities with
\(P_{12}(z_1,z_2)=|z_1-z_2|^{-2d}\), taken from the preprint~\cite{P},
see Section~\ref{sec:status}. In reciprocal charts put
the first pair at \(\zeta x_1,\zeta x_2\), the second at
\(1/y_1,1/y_2\), with \(\zeta=\exp(-T+\ii\theta)\).
Multiply the density by \(|\zeta|^{2d}\prod_j|y_j|^{-2d}\).
The resulting integral against two compactly supported smooth
pair tests \(X,Y\) is the normalized pairing. All marked positions
are distinct within their charts and avoid chart centers.
Take the Fourier coefficient with \(e^{-2\ii\theta}\dd\theta/(2\pi)\).
Write \(h=d/2\), and define
\begin{equation}\label{eq:J}
 J(X)=\int X(x_1,x_2)\,h(x_1-x_2)^2
             |x_1-x_2|^{-2d}\,\dd^2x_1\,\dd^2x_2 .
\end{equation}

\begin{theorem}[Conditional on the properties assumed in Section~\ref{sec:space}]\label{main}
Assume the properties listed in Section~\ref{sec:space}. In the
coefficient space specified there, at \(q=1\) the coefficient of \(T e^{-2T}\) in the spin-two
projection of the normalized separate-pair density is
\[
                         \frac25 J(X)J(Y).
\]
All higher powers of \(T\) at this rate and spin vanish for these
tests. With \(\Omega\) the unit vacuum and
\(\tau=L_{-2}\Omega\), there is a vector \(t\) satisfying
\[
 (L_0-2)t=\bL_0t=\tau,\qquad L_2t=-5\Omega,\qquad B(t,\tau)=-5 .
\]
All other positive modes annihilate \(t\). The coefficient of
\(T e^{-2T}\) for \(t,t\) in this convention is \(10\).
\end{theorem}

The normalization of the logarithm matters. On this grade the
radial generator is \(L_0+\bL_0\). Each of its chiral summands
contributes one copy of the same nilpotent. The theorem deals
with coefficients of plane observables. It makes no identification
of a microscopic local stress partner or of a triangular-site
observable.

\subsection{What the result rests on}\label{sec:status}

\paragraph{Assumptions.}
Theorem~\ref{main} is conditional on the properties listed in
Section~\ref{sec:space}: the pairing with its two commuting Virasoro
actions and the list of possible rates, the annular equations, the
comparisons for trace tests with the order of the limits, and the
continuity in the parameter with the common denominator bound. We assume them, and do not prove
them here. Lemma~\ref{vac} and Proposition~\ref{rank} depend on them too.
The later preprint~\cite{Geo} does not make these assumptions. Its main
theorem, Theorem~1.1, contains the partner with \(b=-5\), and its
Proposition~12.1 contains the coefficient \(\frac25J(X)J(Y)\) and the absence
of higher powers. It rests on other preprints that are not refereed, among
them~\cite{OAI}. We have not checked whether every property assumed in
Section~\ref{sec:space} follows from it.

\paragraph{The plane densities.}
The densities for \(1\le q<4\) are taken from our paper
\cite[Theorem~3.1]{P}, which has not been refereed. It rests on
Theorem~1.1(ii) of a preprint of OpenAI~\cite{OAI2}, which we take as
given: the loops of the critical model in the whole plane converge to
a nested conformal loop ensemble. The explicit value of \(d\) also uses
there a theorem from a preprint of Miller and Yuan~\cite{MY}. These
two preprints have not been refereed either.

For \(q<4\) the proof in~\cite{OAI2} follows an earlier preprint of
OpenAI~\cite{OAI}, and both contain the same estimate, with the
number~(9.7). A public audit~\cite{Jardine}, carried out with AI
agents, concludes that the main theorem of~\cite{OAI} is not
established by the proof as written. The objection concerns this
estimate. The audit rates the finding critical, and reports that three
further AI checks tried to refute it and did not. The audit reports no
gap in the later manuscript, but notes that it could not check the
argument of Section~9 line by line. That the objection applies there
too is our own conclusion. AI readers examined the objection for us. The
first two agreed with the audit. The later ones did not, and neither do
we. Our reason is given in~\cite[Section~1.1]{P}. The estimate~(9.7) is
derived in our note~\cite[Sections~3--5]{Saving} from other statements
of~\cite{OAI}, which the note does not prove, and Section~6 of the note answers
the objection. The point is disputed, and Theorem~\ref{main} depends on it.
Our check does not replace peer review.

The proof of Lemma~\ref{vac} also uses the M\"obius invariance of the whole
loop ensemble in the plane. It comes from the same limit, by a published
theorem on the conformal loop ensemble, see~\cite[Proposition~2.2]{P}.

\paragraph{What needs none of these.}
Lemma~\ref{cont} and the sufficient bound given after it use only complex
analysis.

\paragraph{Change since version 3.}
Version~3 of December 24, 2026 did not mention that~\cite{Geo} proves the same
coefficient and the same coupling without the assumptions of
Section~\ref{sec:space}. The abstract and the paragraph on the assumptions now
say so, and the reference is new. The theorem and its proof are the same.

\paragraph{Change since version 2.}
Version~2 of December 23, 2026 said that the estimate~(9.7) is written out
in~\cite{Saving}. That note derives it from other statements of~\cite{OAI},
which it does not prove. The text above now says so. Nothing else has changed.

\paragraph{Changes since version 1.}
Version~1 of December 16, 2026 listed the properties of
Section~\ref{sec:space} without saying that they are assumed. It also did
not say that the densities rest on preprints which have not been
refereed, or that a public audit disputes a step which the proof of one of
them shares with~\cite{OAI}. The abstract, this section, the wording of Theorem~\ref{main} and
Section~\ref{sec:space} now say so. The references
\cite{MY,OAI,OAI2,Jardine,Saving} are new, and journal references were added.
The content of the theorem and its
proof are the same.

\section{The paired coefficient space}\label{sec:space}

Approach \(q=1\) from above, writing
\[
 \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)},\quad
 u=\kappa/4,\quad
 d=\frac{(8-\kappa)(3\kappa-8)}{32\kappa},\quad
 c=\frac{(3\kappa-8)(6-\kappa)}{2\kappa}.
\]
At \(\kappa=6\), \(d=5/48\). An ordinary test prescribes an
exact partition of separated marks without singleton blocks in
the completed configuration. Private lists have no block shared
across the cut. For an interior list of \(m\) marks the primary
factor is \(|\zeta|^{md}\). The coefficient at total rate \(a\)
and spin \(p\) is the polynomial in \(T\) multiplying
\(e^{-aT+\ii p\theta}\). The lattice limit is always first.

We assume the following properties, and do not prove them here. They
distinguish the separated marked limits from the ordinary radial
expansion of \cite{R}.

\paragraph{Pairing and support.}
Take the quotient by vectors pairing to zero against all compatible
tests. We assume that it carries a nondegenerate symmetric bilinear
form \(B\), with \(L_n^\top=L_{-n}\), the conjugate adjunction and
commuting Virasoro actions at \(c\). The total generator \(\mathcal D\)
is \(L_0+\bL_0\), and spin \(L_0-\bL_0\) is diagonal.
At grade \((a,p)\) the pairing polynomial equals
\(B(\exp[-T(\mathcal D-a)]x,y)\). Negative-mode words on
ordinary projections span each grade. Positive-mode contours
on these projections act by Ward differentiation on the marks.
Distinct shared counts pair to zero. The vacuum has norm one
and empty translation contour.

We assume all finite orders of the ordinary private expansion with
scalar origins
\[
 D_l=d+(u/2)l(l+1)\quad(l\ge0),\qquad
 B_j=(u/2)j(j+2-2/u)\quad(j\in\Z)
\]
and angular origins
\[
 A_k+\frac{u m^2}{2k^2},\qquad
 A_k=\frac{k^2-(u-1)^2}{2u},\qquad k\ge2,\quad m\in\Z .
\]
Scalar origins have spin zero and angular origins have spin \(m\).
A grade shift \(N\ge0\) is integral and changes spin by at most
\(N\) with the parity of \(N\). The expansions are locally finite
with finite logarithmic degrees. Positive shared count costs a
positive annular power. We assume the same support restrictions for
bounded interior trace tests on a private pair, rotating the whole
test.

\paragraph{Annular equations.}
We assume the following. At each order the disc equations are triangular in the number of
remaining chords. A lower grade enters by the Taylor action of
the transition chart with degree given by the grade difference.
The highest logarithmic coefficient of an unforced difference
solves the homogeneous equation. At zero and one chord the
rotation-mean positive restart has a simple constant ground
solution, fixed by its empty-disc value. The nonzero-spin
homogeneous difference is zero when the empty data vanish.
At \(k\ge2\) only the angular origins at count \(k\) are possible
homogeneous ambiguities. The lowest angular solution at fixed
\(k,m\) has no logarithmic power. The restart on one private
block uses one sign character, including at a remaining chord.
Earlier loops constant on the protected disc contribute only
exterior factors.

\paragraph{Local tests and limits.}
We also assume the following comparisons, which are needed with a trace
test.
\begin{enumerate}[leftmargin=1.8em]
\item Bounded smooth tests of complete traces in a protected
patch are retained under marked convergence, including their
tested chart derivatives. In a separated four-mark row their
normalized expectation divided by the unweighted row is obtained
by the same ratio of intrinsic loop tests as individual mark
tolerances tend to zero at fixed positive ratios. Those tests
record the partition by looping separations and cut off the
conformal radius on each singleton side. Under a Möbius change
of coordinates that radius is multiplied by the absolute
derivative at the mark. The comparison uses the full intrinsic
event before deleting visiting singleton loops.
\item Local confinement at two separated pairs has a relative
power error after normalization, uniformly for bounded payoffs
at fixed cutoffs. We use the annular blocking and separated
mixing estimate of \cite[Proposition~2.9]{DM}, with the
site-arm bounds at the marked boxes.
\item The separated Ward limits are limits of bounded complete-trace
observables after cutoff removal. For each finite matrix, extraction
in the main gap commutes with each successive contour extraction
as an operation on a whole row or column. This is needed at one
physical contour on either side with fixed buffers. In the reciprocal
coordinate \(y\) the factor \(y^{-4}\) stays inside the integral.
The stress projection of the contour on a pair of vacuum amplitude
\(g\), divided by \(g\ne0\), is \(L_{-2}\Omega\).
\end{enumerate}
The first comparison is stronger than convergence of scalar point
probabilities. The last one concerns successive limits and does
not demand a simultaneous expansion at all detector scales.

\paragraph{Parameter limit.}
At each fixed positive time we assume continuity of ordinary samples
to \(\kappa=6\), including derivative tests, and the common
denominator bound of Lemma~\ref{cont} below. We assume these
properties on ordinary tests only.

\section{A single vacuum functional}

At \(\kappa=6\) the scalar origins are nonnegative and only
\(B_0\) is zero. To reach spin two at total two from a scalar
requires shift at least two. In particular \(B_{-2}=2\) cannot
enter. For \(k\ge3\) the rates start at \(35/12\). At \(k=2\)
they start at \(5/4+3m^2/16\), so only \(m=2,N=0\) can
contribute. At total one and spin one only the shifted vacuum
can occur. These exclusions persist locally by the explicit
bounds, leaving the spin-two group
\begin{equation}\label{rates}
        \alpha=2,\qquad \beta=1+6/\kappa,\qquad
        \Delta=\beta-2=(6-\kappa)/\kappa .
\end{equation}
For nearby \(\kappa<6\) the \(\beta\) term has no logarithms.
A lower forcing would require a second origin at the same order,
and the unshifted angular term is simple in logarithmic degree.

\begin{lemma}\label{vac}
On private pair rows, including one bounded local trace test,
there is a common vacuum functional \(G\). It satisfies
\(G(D_1 X)=G(D_1^2 X)=0\), where \(D_1\) is the infinitesimal
chart action of \(z^2\partial_z\), including site weights.
\end{lemma}
\begin{proof}
In each crossing comparison there is only one inside block.
At rate zero the only surviving character gives the positive
restart. Its one-dimensional ground solution supplies one
inside functional regardless of the exterior table. Induction
on the number of remaining chords adds no zero homogeneous
solution. Thus all vacuum coefficients factor through \(G\).

To identify \(G\), take a second pair at distance \(R\) with
separation comparable to \(R\). Confine the inner and outer
verdicts inside \(R^{1/3}\) and outside \(R^{2/3}\), respectively.
A change on a successful term requires an extra annular crossing,
including when the two clusters become identified. Disjoint
annular blocking and the local arm bounds give \(O(R^{-\eta})\)
in normalized units for some \(\eta>0\). Mixing separates the
confined events with a power error. A bounded trace test costs
at most its supremum in the error estimates. First take the mesh
limit, then \(R\to\infty\). The limiting product identifies \(G\)
with the physical two-site marginal in its own chart. The same
comparison applies to a shrinking remote pair by using collars
centered at that pair.

Consider \(f(z)=z/(1-az)\) for small complex \(a\). At fixed
\(R\) use the intrinsic ratio comparison with the mapped points
at common tolerance \(\epsilon\). Pull it back to the original
points with tolerances \(\epsilon/|f'(z_i)|\). The ratios agree
by Möbius invariance of the unmarked ensemble, transport of the
complete traces, and the radius transformation. The comparison
is made before imposing any chart-dependent deletion. The
unweighted row is covariant by the point law, so multiplication
back restores exactly the site weights. Choose
\(y_\pm=\pm\ii R e^{-\ii\arg a}\) for the outer pair when \(a\ne0\).
Then \(|f'(y_\pm)|=(1+|a|^2R^2)^{-1}\) and the image separation
is \(2R/(1+|a|^2R^2)\). The weighted outer two-point factors
agree. Taking \(R\to\infty\) after removing the cutoffs gives
\(G(f\cdot X)=G(X)\). The flow has generator \(z^2\partial_z\).
Differentiating once and twice in its holomorphic parameter gives
the assertions.
\end{proof}

\begin{proposition}\label{rank}
For nearby \(\kappa<6\), the rate-two spin-two coefficient for
an ordinary private pair \(X\) against an ordinary private list
\(Y\) is
\[
                     X_\kappa=\frac{2J_\kappa(X)J_\kappa(Y)}{c}.
\]
Here \(J_\kappa(Z)=B(\tau,[Z]_{2,2})\), and brackets denote
projection to total rate and spin.
\end{proposition}
\begin{proof}
At degree one the only possible chart functional is \(GD_1\),
which vanishes even at six. At degree two, factoring the flow of
Lemma~\ref{vac} from \(z+a z^2+b z^3+\cdots\) leaves the cubic
coefficient \(b-a^2\). Thus only \(GD_1^2\) and \(GD_2\) can
enter, where \(D_2\) is the cubic infinitesimal action.
The first vanishes. On the kernel of the second all lower
forcing vanishes by composition, and there is no homogeneous
ambiguity at this spin and rate because \(\beta\ne2\).
Induct first on the grade and then on chord count, applying
the homogeneous argument also to the highest positive logarithmic
power. This proves absence of logarithms here and rank at most
one uniformly over finite arrays of the specified rows.

Pass to the physical contours successively. Each minor remains
zero because the operations on a bounded test scale a whole row
or column and then take its limit. Vacuum factorization on ordinary
lists and the positive cost of a shared block give precisely the
vacuum line at grade zero by spanning. Inserting the normalized
contour on both sides therefore gives the minor
\[
       \det\begin{pmatrix}c/2&J_\kappa(Y)\\
                    J_\kappa(X)&X_\kappa\end{pmatrix}=0.
\]
Here \(B(\tau,\tau)=c/2\) by the Virasoro commutator. For a pair,
the derivative of the two-point function under \(z^3\partial_z\)
contributes \(-2h(x_1^2+x_1x_2+x_2^2)\) times that function.
Adding the weight contribution \(3h(x_1^2+x_2^2)\) yields
\eqref{eq:J}. This proves the proposition.
\end{proof}

\section{The collision in ordinary tests}

\begin{lemma}[Continuity of a group of rates]\label{cont}
Let \(f_\eta(T)\) be a tested angular coefficient with an
all-order expansion in locally finite real rates and polynomial
factors. Assume bounded samples \(f_\eta(jb)\) at a fixed step \(b>0\),
continuous at \(\eta_0\) for each \(j\). Suppose on each fixed disc
the generating functions \(U_\eta(z)=\sum_{j\ge0}f_\eta(jb)z^j\)
have polynomial denominators of uniformly bounded degree, normalized
to maximum coefficient one, with locally uniformly bounded holomorphic
numerators. For a group of poles separated from the rest by a common
open annulus about the limiting pole, its total contribution at each
grid time converges to the corresponding contribution at \(\eta_0\).
\end{lemma}
\begin{proof}
Along any sequence pass to convergent denominators and locally
convergent numerators. The limiting denominator is nonzero as a
polynomial. On \(|z|<1\) the bounded samples identify the quotient
by dominated convergence, hence throughout by meromorphic continuation.
Choose the circle in the separating annulus avoiding limiting roots
and zero, enclosing just the group. The negative contour integral
of \(U_\eta(z)z^{-j-1}\,\dd z/(2\pi\ii)\) gives its contribution at
\(jb\). Indeed a term \(T^k\exp(-aT)\) yields the corresponding
derivative of the geometric series with pole at \(\exp(ab)\).
Truncation beyond the circle leaves a holomorphic remainder. Uniform
convergence on the circle proves the claim. The limit is independent
of the extracted subsequence.
\end{proof}

Here is a sufficient positive-time bound for the denominator condition.
For all \(l\ge1,n\ge1\), require each \(l\)-row minor of
\(\big(f_\eta((n+i+j)b)\big)_{i\ge0,\,0\le j<l}\)
to have modulus at most \(D^l(B/\sqrt l)^{(n-1)l}\) with common
\(D,B\). Given a desired disc, choose a larger radius \(R\) and
\(l\) with \(\theta R<1\), \(\theta=B/\sqrt l\).
Choose rows attaining at least half the supremum of the determinant.
Cramer's rule bounds the coordinates of every row in this basis by
two. The smallest singular value is at most the geometric mean of
all singular values. Thus a vector of maximum coordinate one pairs
with every row to order \(O_l(D\theta^{n-1})\). If all minors
vanish use a common kernel vector.

Reverse this vector into the coefficients of a polynomial \(Q_n\)
of degree at most \(l-1\). Truncate \(Q_n U_\eta\) before degree
\(n+l-1\) to obtain \(P_n\). The tail coefficients satisfy the
preceding bound. Hence \(P_{n+1}Q_n-P_n Q_{n+1}\) starts at
degree \(n+l-1\), has only \(O(l)\) possible terms, and is
\(O_{l,R}((\theta R)^n)\) on \(|z|\le R\). Between the desired
radius and \(R\) choose a circle avoiding every root modulus of
\(Q_n\) by at least \(\delta/(1+n)^2\) for all \(n\), possible by
summability for small fixed \(\delta>0\). Factoring each polynomial
and using its normalization gives a lower bound
\(c(1+n)^{-2(l-1)}\) there. The ratios \(P_n/Q_n\) are uniformly
bounded on that circle by telescoping. The polynomials \(P_n\)
are thus bounded inside by the maximum principle. Subsequence limits
of \(P_n,Q_n\) give the stated representation by agreement of
Taylor coefficients. The estimates are uniform even though the
chosen circle may vary.

Use a fixed sufficiently late starting time, translating the
sample variable in the lemma. By \eqref{rates} the isolated group
for \(\kappa<6\) is
\[
 X_\kappa(e^{-2T}-e^{-\beta T})+
                    (X_\kappa+Y_\kappa)e^{-\beta T}
\]
with \(Y_\kappa\) the other coefficient. Ward differentiation
against fixed smooth tests gives \(J_\kappa\to J_6\).
Since \(\Delta/c\to1/5\), Proposition~\ref{rank} implies
\[
            \Delta X_\kappa\to\tfrac25 J_6(X)J_6(Y).
\]
The first term thus has a limit at every fixed time. Convergence
of the group at one sample forces convergence of the sum of the
amplitudes. The limiting polynomial at rate two agrees at infinitely
many times with a linear polynomial of the asserted slope, hence
is that polynomial. No comparison at diverging time and varying
\(\kappa\) is used. In particular for \(Y=X\) supported in small
discs about distinct real positions, real nonnegative smears give
a nonzero answer by \eqref{eq:J}.

\section{From a measured logarithm to a partner}

At \(\kappa=6\) write \(x=[X]_{2,2}\) with \(J_6(X)\ne0\).
On this grade put \(N=L_0-2=\bL_0\), so \(\mathcal D-2=2N\).
The linear term gives
\begin{equation}\label{nx}
 B(Nx,Y)=-J_6(X)B(\tau,Y)/5
\end{equation}
against every ordinary exterior test. We must check the other
vectors in the spanning assertion.

First \(L_1x=0\). Moving its contour by Ward and integrating by
parts leaves a private pair test at total one and spin one.
Its ordinary pairings vanish by the degree-one calculation, valid
also at six. The only additional negative word at this grade is
\(L_{-1}\Omega=0\). Thus nondegeneracy gives the claim.
The conjugate mode would have total one and spin three, excluded
by the list and the vacuum descendants.
We have \(L_2x=J_6(X)\Omega\) by adjunction. The conjugate image
is absent by spin, and all higher images vanish by grade.

Commuting a positive mode past \(N\) now gives the nilpotent
at the shifted grade acting on zero or on the vacuum. Hence all
positive modes kill \(Nx\), and they also kill \(\tau\) since
\(c=0\). Both sides of \eqref{nx} vanish against every nonempty
negative word. Spanning and nondegeneracy give the vector identity
\(Nx=-J_6(X)\tau/5\). Set \(t=-5x/J_6(X)\). This gives all
relations of Theorem~\ref{main}. In particular
\[
 B(e^{-T\mathcal D}t,t)=e^{-2T}\big(B(t,t)+10T\big).
\]
The constant term depends on the choice of partner. Adding a
multiple of the stress changes that constant and preserves the
linear coefficient.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical
arguments and with drafting and editing this manuscript. The checks
by AI agents were informal.

\end{document}